\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{mathpazo}
\usepackage[scaled=.93]{helvet}
\usepackage[letterpaper,textwidth=420pt,textheight=615pt,centering,headheight=15pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,graphicx,enumitem}
\usepackage{xcolor,microtype,fancyhdr,caption,placeins,titlesec}
\definecolor{navy}{HTML}{17364B}
\definecolor{greenink}{HTML}{00645E}
\definecolor{slate}{HTML}{4B6071}
\usepackage[colorlinks,linkcolor=greenink,citecolor=greenink,urlcolor=greenink,bookmarksnumbered]{hyperref}
\hypersetup{bookmarksopen=true,bookmarksopenlevel=1,pdftitle={Inspection Marginals and the Cost of Disclosing Ties},
 pdfauthor={Adam Guetz},pdfsubject={One-sided deficiency for binary words with a hidden inspection law}}
\newcommand{\draftdate}{December 23, 2026}
\title{Inspection Marginals and the Cost of Disclosing Ties}
\author{Adam Guetz}
\date{\draftdate}
\titleformat{\section}{\large\sffamily\bfseries\color{navy}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{greenink}}{\thesubsection}{.65em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .6ex minus .2ex}{1.4ex}
\titlespacing*{\subsection}{0pt}{1.7ex plus .4ex minus .1ex}{.9ex}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=1.55em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Ex}{\mathbb E}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\nil}{\varnothing}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\EE}{\mathsf E}
\newcommand{\OO}{\mathsf O}
\newcommand{\DD}{\mathcal D}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\TV}{\operatorname{TV}}
\newcommand{\topic}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\smalltab}{\small\setlength{\tabcolsep}{4pt}}
\begin{document}
\thispagestyle{empty}
\pdfbookmark[0]{Inspection Marginals and the Cost of Disclosing Ties}{title}
\noindent{\small\sffamily\bfseries\color{greenink}LEARNED RESPONSE LABS\hfill \draftdate}\par
\vspace{7pt}\hrule height .7pt\vspace{17pt}
\noindent{\fontsize{23}{27}\selectfont\sffamily\bfseries\color{navy}%
Inspection Marginals and the Cost\\[2pt]of Disclosing Ties\par}
\vspace{13pt}
\noindent{\large\textbf{Adam Guetz}\footnote{Learned Response Labs.
\href{mailto:learnedresponselabs@gmail.com}{learnedresponselabs@gmail.com}.
ORCID \href{https://orcid.org/0000-0003-0105-4628}{0000-0003-0105-4628}.
See \hyperref[sec:process]{A note on process} for authorship and review status.}}\par

\vspace{14pt}
\noindent\textbf{Abstract.}
Two independent readings of each bit of an unknown word can disagree.
A hidden random set specifies which disagreements are reported as ties.
How accurately can the record at reading accuracy $3/4$ simulate the record at $13/16$?
We study the one-sided deficiency with worst-word total variation.
Uniform even and odd inspection masks agree on every proper subset of positions.
Odd parity costs more at lengths four and five and less at six.
For four positions with fixed triple marginals, we give a family in which both extreme
laws have the same minimum cost and every interior law costs more.
At three positions an explicit threshold decides whether all laws with the prescribed
pairs make whole-word guessing sharp.
For independent inspections, the hidden Hamming radius at the \emph{next} word length
determines whether the first excess is linear. We give its coefficient, the quadratic
coefficient when the positive radius stays fixed, and a matching simulation at every rate
for length five. The proofs use bounded rewards and explicit randomized maps.

\section{What can lower marginals tell us?}\label{sec:intro}
Suppose four positions are inspected with a hidden mask drawn uniformly from the
eight even subsets. A second device uses the eight odd subsets. A person who can
examine any three positions sees exactly the same distribution from either device,
even with the true word revealed. Yet a simulator asked to reproduce the whole record
at a higher accuracy incurs different errors. The difference is small enough that its
sign is worth checking with exact arithmetic.

This paper asks what can be inferred from the inspection probabilities, from all the
lower marginals together, and from the full law. Throughout, the law is known to
the simulator. When we compare laws, we optimize the simulator separately for each.
The draw of the mask remains hidden. This distinction matters if a single rule must
serve several possible laws.

\subsection{The experiment}
Let $x\in\{0,1\}^n$ be an unknown word. Conditional on $x$ the $2n$ readings
are independent, two per position, each correct with probability $w$.
Draw $I\subseteq[n]$ with law $\mu$, independently of $x$ and the readings.
An agreement gives its common sign. Resolve each disagreement by an independent
fair coin and flag the disagreement exactly when its position is in $I$.
A flagged sign can be erased and regenerated independently, so we use the alphabet
$\{0,1,*\}$ with $*$ for a flag. The local probabilities are
\begin{equation}\label{eq:channel}
\begin{array}{c|ccc}
 &\text{correct sign}&\text{wrong sign}& *\\\hline
 i\notin I&w&1-w&0\\
 i\in I&w^2&(1-w)^2&2w(1-w).
\end{array}
\end{equation}
In particular the common rate $r$ in this paper is an inspection probability.
The flag probability is $2w(1-w)r$.

Let $P^x$ and $Q^x$ denote the two observation laws for the same $\mu$ with
$p=3/4$ and $q=13/16$ respectively. For a stochastic matrix $K$ on whole records put
\begin{equation}\label{eq:cost}
 D_n(\mu)=\min_K\max_x\TV(P^xK,Q^x),\qquad
 \TV(U,V)=\tfrac12\sum_y|U(y)-V(y)|.
\end{equation}
The order is important. A single randomization must work for every true word. It
may use the entire observed record before producing any output. It may change
the flags. There is no restriction to coordinatewise or online decisions.

\subsection{Main results and context}
Blackwell's ordering compares experiments by decision performance or by exact
randomization \cite{Blackwell}. Le Cam's deficiency permits approximation
\cite{LeCam,Torgersen}. We give the elementary one-sided inequality needed here
with total variation normalized to have maximum one. Each bit has its own unknown
truth, and the words range over the full binary cube.
Our results concern finite experiments at these two fixed accuracies.
Sample amplification asks for a larger sample that passes for a genuine one
\cite{Amplification}. Here the number of positions stays fixed and each reading becomes
more accurate. Exact leading coefficients of a deficiency are known for a different task,
the reconstruction of shuffled histograms from a retained statistic \cite{Shuffle}.

\begin{itemize}
\item Section~\ref{sec:fiber} recovers the interval of joint laws consistent with all
one-position deletions and treats a sharpness question with three positions.
\item Section~\ref{sec:parity} compares the full even-to-odd mixtures at four, five and
six positions. Section~\ref{sec:range} shows why evaluating the endpoints of an interval
of completions can miss its full variation.
\item Section~\ref{sec:onset} uses the set of optimal decisions at zero inspection
to find the first excess at every fixed length. Sections~\ref{sec:five} and~\ref{sec:initial}
give exact curves on the entire five-position interval and on initial intervals at six
through nine.
\end{itemize}

The companion paper \cite{Partial} already contains several of these prices.
Its Theorem~6 treats every exchangeable mask law at three positions and its
Theorem~12 every such law at four and five. The prices in Theorem~\ref{thm:parity}
at four and five positions and those in Theorem~\ref{thm:range} are instances of
the latter. Its Sections 8--9 give the fixed-length onset and the five-position curve.
Its Appendix~C prescribes only the inclusion probabilities of sites and pairs, at five
positions and small rates, and gives the sharp range of prices.
The derivations here are self-contained and use one method of matching rewards and mass
transfers.
This paper adds the criterion for unequal pairs in Theorem~\ref{thm:pair}, the
reversal at six positions, the interior maximum at fixed triples and the explicit
intervals of Section~\ref{sec:initial}.

\section{Matching simulations and decisions}\label{sec:method}
Use a uniform prior on words. A reward $R(x,y)\in[0,1]$ pays for reporting $y$
at truth $x$. Write $V_P(R)$ for the best expected payment of any source decision.
The truthful target score pays for reporting the target observation itself.
For a kernel $K$, a shortage at $(x,y)$ means $Q^x(y)>(P^x K)(y)$.
The reverse strict inequality is a surplus.

\begin{lemma}[Matching criterion]\label{lem:match}
For any such reward,
\[
 \Ex_Q R(X,Y)-V_P(R)\le D_n(\mu).
\]
Equality holds for a proposed simulator if its total variation is constant over truths,
every action used on a positive-probability input is source-optimal conditionally on
that input, and $R$ pays one on all shortages and zero on all surpluses.
\end{lemma}
\begin{proof}
A simulator followed by truthful reporting is an allowed source decision.
At each truth the target score minus its simulated counterpart is at most total
variation. Equality requires exactly the stated payments on positive and negative
differences, leaving zero differences free. Average over the prior and bound by
the largest row. The remaining equalities follow from the other two conditions.
\end{proof}

\subsection{An exact reduction for the witnesses}
For a permutation-invariant mask law let $f$ count flags and $e$ incorrect signs
among the $n-f$ visible signs. Write
\begin{equation}\label{eq:weight}
 X_{fe}=2^{-f}\Prb_p(f,e),\quad Y_{fe}=2^{-f}\Prb_q(f,e),\qquad
 P_f=X_{f0},\quad Q_f=Y_{f0},\quad S_f=P_f-Q_f .
\end{equation}
The factor $2^{-f}$ is the success probability of guessing the flags fairly.
In particular $\sum_f P_f=p^n$ and $\sum_f Q_f=q^n$ by \eqref{eq:channel}.
These are weighted masses. Restore $2^f$ when adding ordinary deficits.
For our symmetric kernels, permutations and independent bit flips make probabilities
uniform within each class at fixed truth and TV constant over truths.

A transfer of $t$ units from $f$ to $g<f$ means using the fraction $t/P_f$
of the \emph{original} rows with $f$ flags. Retain $g$ uniformly chosen flags,
keep the signs and fill the released positions by independent fair bits.
This adds $t$ to the weighted perfect mass at $g$. Use disjoint fractions,
copy the rest and skip zero rows. A transfer to zero flags adds $\psi_f t$
to the ordinary mass of full reports with one error, where
\begin{equation}\label{eq:psi}
 \psi_f=f+\frac{X_{f1}}{P_f}\quad(f<n),\qquad \psi_n=n .
\end{equation}
Use the quotient only on positive rows. One error can be native or occur in
one of the new guesses. The kernel never tests which signs are correct.

\begin{lemma}[All labelled actions]\label{lem:copy}
Suppose a reward $R(f,e)$ is nonincreasing in $e$ at each $f$.
For a given input flag count $f$ and output flag count $g$, it is optimal to copy
as many available signs as possible. Let $K_{fg}(e,i)$ be the probability of $i$
output errors given $e$ input errors when the positions are selected uniformly.
If $g\le f$, this is the law of $e+\Bin(f-g,1/2)$. If $g>f$, it is
\[
 K_{fg}(e,i)=
 \frac{\binom ei\binom{n-f-e}{n-g-i}}{\binom{n-f}{n-g}} .
\]
Copying the record is optimal exactly when for every $f,g$
\begin{equation}\label{eq:copy}
 \sum_e X_{fe}R(f,e)\ \ge\
 \sum_{e,i} X_{fe} K_{fg}(e,i)R(g,i).
\end{equation}
\end{lemma}
\begin{proof}
Given a record and a compatible mask, posterior correctness at each sign is
independent with probability $p$ or $p^2/(p^2+(1-p)^2)=9/10$. A flagged bit
is fair. Replacing a reversed sign by the observed sign or a guess by an available
copied sign can only help, conditionally on every mask. Under the uniform prior,
the observed sign values give no information about the mask beyond the flag set.
After averaging, all choices of the same number of available signs are equivalent.
The posterior error count at any such input is proportional to $X_{fe}$ as $e$ varies,
by sign and permutation symmetry. The two transitions now follow by counting,
and the omitted normalizing factor is the same for every $g$.
\end{proof}

A zero input row gives a zero inequality. When copying is optimal, an exact match
requires equality in \eqref{eq:copy} on every transfer. This argument restricts the
checks of a proposed reward. It does not constrain the simulator in \eqref{eq:cost}.

\section{One missing interaction}\label{sec:fiber}
Suppose the inspection law is given after deletion of any one position.
For each proper $A\subset[n]$ the data determine $m_A=\Prb(A\subseteq I)$,
with $m_\nil=1$. The corresponding flag probabilities also determine these moments
at known accuracy $w$, by dividing the probability of flags throughout $A$
by $[2w(1-w)]^{|A|}$.
In the language of contingency tables, all $(n-1)$-way margins of a binary $n$-way table
are fixed. Dobra and Fienberg note that one cell then determines every other and that
nonnegativity gives sharp bounds \cite[Section~4]{DobraFienberg}. We record the resulting
interval in terms of the full-set probability.

\begin{proposition}[All completions]\label{prop:fiber}
Suppose each supplied table is nonnegative and normalized and the tables agree on
every overlap. Put
\[
 b_J=\sum_{J\subseteq A\subsetneq[n]}(-1)^{|A|-|J|}m_A,\qquad
 \epsilon_J=(-1)^{n-|J|}.
\]
With $d=\Prb(I=[n])$, all completions are exactly
\begin{equation}\label{eq:fiber}
 \mu_d(J)=b_J+\epsilon_J d,\qquad
 \max_{\epsilon_J=1}(-b_J)\le d\le\min_{\epsilon_J=-1} b_J .
\end{equation}
In particular, the interval can be empty or a single point.
\end{proposition}
\begin{proof}
Inclusion--exclusion for the event $I=J$ gives the formula with the full-set moment
separated. Nonnegativity gives the interval. Conversely the inverse sum over $J\supseteq A$
recovers all the moments, including normalization, and the proper moments determine every
supplied table. Changing $d$ adds opposite masses at the ends of each cube edge.
\end{proof}

No permutation symmetry is needed here. If equal marginal rates are required, also
check equality of the singleton moments. On each triple, equality of the inspection laws
implies equality of the corresponding observation laws at both accuracies and each truth
by \eqref{eq:channel}.

\subsection{When the pairs determine sharpness at three positions}
Assume $n=3$ and a common inspection rate $r$. Let $u_{ij}$ be the pair inclusions,
$B=u_{12}+u_{13}+u_{23}$, $m=\min u_{ij}$, and $B_*=B-m$.
For $\{i,j,k\}=[3]$ the masses of the empty mask, singleton $i$, pair $jk$ and
full mask are respectively
\[
 a=1-3r+B-d,\qquad b_i=r-u_{ij}-u_{ik}+d,\qquad c_i=u_{jk}-d,\qquad d .
\]
In this subsection $b_i$ denotes an atom, not the intercept in \eqref{eq:fiber}.
Thus the feasible interval is $[d_-,d_+]$ with
\[
 d_-=\max(0,B_*-r),\qquad d_+=\min(m,1-3r+B).
\]
Completing flags by fair guesses yields the whole-word difference
$\Delta=q^3-p^3=469/4096$. Copying all signs maximizes the chance of a correct
whole word. The issue is whether its reward difference attains the simulation cost.

\begin{theorem}[Pair criterion]\label{thm:pair}
For feasible data put
\[
 d_c=\frac{126000B-246528r}{51273},\qquad
 z=\frac{(3/4)(r-B_*/4+d/16)}{1-3r/4+B/16-d/64}.
\]
The price satisfies
\begin{equation}\label{eq:pairprice}
 D_3(\mu_d)=\Delta+\frac{3+z}{6-z}\,
          \frac{\pos{126000B-246528r-51273d}}{2^{24}} .
\end{equation}
Consequently the pairs force sharpness if $d_c\le d_-$ and force strictness if
$d_c>d_+$. They allow both answers exactly when $d_-<d_c\le d_+$.
In this last case sharpness holds on $[d_c,d_+]$, including its left endpoint.
\end{theorem}

\begin{example}[An asymmetric family]\label{ex:pairs}
Use $r=2/3$ and $(u_{12},u_{13},u_{23})=(4,4,5)/9$.
The interval is $[1/3,4/9]$. For $0\le t\le1$, set $d=(3+t)/9$.
In the order $\nil,1,2,3,12,13,23,123$, the masses are
\[
 \tfrac19(1-t,\,1+t,\,t,\,t,\,1-t,\,1-t,\,2-t,\,3+t).
\]
Here $z=(189+3t)/(337-t)$ and
\[
 D_3(\mu_d)-\Delta=
 \frac{400\pos{557-5697t}}{2^{24}(611-3t)} .
\]
The excess falls from $13925/640679936$ to zero at $t=557/5697$, while every pair
law stays fixed.
\end{example}

\subsection{Proof of Theorem~\ref{thm:pair}}
With the exact flag set $F$ as subscript, use $P_F$ for the source probability of
that set with all signs correct, multiplied by $C2^{-|F|}$ for $C=2^{24}$.
Write $E_{F,i}$ for the same cell with just sign $i$ wrong, and $Q_F,T_{F,i}$
for the analogous target cells. A mask $I\supseteq F$ contributes
$Cw^{3+|I|-|F|}(1-w)^{|F|}$ to the perfect cell before multiplying by its
probability. An error at $i$ adds a multiplicative factor
$((1-w)/w)^{1+\ind_{i\in I}}$.

\topic{The decision}
Write $M=P_\nil$, choose $i$ maximizing $E_{\nil,i}$, and put $N=M+E_{\nil,i}$,
$g=M/N$. Under the law tilted by $p^{|I|}$, the inclusion probability of $h$ is
\[
 z_h=\frac{p(r-(u_{hj}+u_{hk})/4+d/16)}{\Ex[p^{|I|}]},\qquad
 \Ex[p^{|I|}]=1-3r/4+B/16-d/64,
\]
where $j,k$ are the other positions. Expand
$p^{|I|}=\prod_h(1-\ind_{h\in I}/4)$ to see these identities. Hence
$E_{\nil,h}/M=(1-z_h)/3+z_h/9$ and $z=z_i=\min_h z_h\in[0,1]$.
It follows that $g\ge3/4$ and $2g-1=(3+z)/(6-z)$.

Put $b=\sum_h b_h$ and $c=\sum_h c_h$. Summing over masks gives
\begin{align*}
 L&=C\Delta+M-Q_\nil=\sum_{F\ne\nil}(Q_F-P_F)\\
  &=-82176b-38352c+80199d=126000B-246528r-51273d .
\end{align*}
Pay $2^{-|F|}$ on perfection and zero otherwise. If $L>0$ multiply all
nonempty-flag payments by $2g$. The payments stay in $[0,1]$. On an input with
flags, copying maximizes completed whole-word success and earns the largest multiplier.
On a full input the best pair omits $i$ and has perfect probability $N/M$ times
the full success probability. Its reward is at most $g$, with equality if $L>0$.
Dropping more signs cannot help since each retained sign has conditional correctness
at least $p>1/2$ even when the mask is given. This proves the lower bound
$\Delta+(2g-1)\pos{L}/C$.

\topic{Matching all perfect cells with flags}
For singleton flag $h$, direct counting gives demand
\[
 \sigma_h=Q_{\{h\}}-P_{\{h\}}=-82176b_h+43824(c-c_h)+118551d\ge L .
\]
Supplies $W_F=P_F-Q_F$ are $126000c_h+74727d$ for the pair complementary
to $h$, and $51273d$ for the triple. If $L>0$, erase sign $i$ on a fraction
$2L/N$ of full inputs. This supplies $L$ to singleton $i$. The fraction is
less than $1/16$ since $L\le80199$ and $M\ge Cp^6$.

Send each multi-flag supply to remaining positive singleton demands in its set,
as needed. To send $t$ to $G\subset F$ use fraction $t/P_F$ of the original
inputs with flags $F$ and fill $F\setminus G$ fairly. Send all surplus, including
any surplus at singletons, to full reports. The following three inequalities ensure
that the assignment exists.
\begin{itemize}
\item One demand fits because $\sum_{F\ni h}(P_F-Q_F)=82176r\ge0$.
\item Any two positive demands can use all the multi-flag supplies. Their sum fits
since the omitted $\sigma_h$ is at least $L$ and $\sum_h\sigma_h=L+\sum W_F$.
\item All three demands, when positive, fit by total balance after the erasure.
\end{itemize}
For sufficiency take a feasible partial assignment of maximum total flow.
Starting at an unsatisfied demand, follow edges to eligible suppliers and then
positive flows back to other demands. An unused supply would give an augmenting
path. Otherwise all reachable suppliers are exhausted within the reachable demands,
contradicting the relevant subset inequality.

\topic{Covering the errors}
With $f=1,2$ flags the ratio for an erroneous cell is at most
$(13/12)^{5-f}(3/4)^{f+1}<\min(1,(13/12)^3(3/4)^f)$.
This follows by counting successes and failures in each mask contribution.
On each positive row the fraction retained is $\min(1,Q_F/P_F)$,
at least the right-hand side by counting the success factors at perfection.
For two or more full errors the ratio is at most $(13/12)^4(3/4)^2<4/5$.
For one full error at $h$ the source margin is
\[
 E_{\nil,h}-T_{\nil,h}
 =282624a+82176b+118272b_h+126000(c-c_h)-43824c_h+74727d .
\]
Equal rates imply $c_h-c_j=b_h-b_j$, so $c_h\le b_h+c-c_h$.
The margin is at least $74727d\ge\pos{L}/2$. The loss due to erasure
is at most this much since $E_{\nil,h}/N\le1-g\le1/4$.

Only full perfection is short. It gains $-L$ if $L\le0$ and loses
$2gL$ otherwise. Thus its deficit is $C\Delta+(2g-1)\pos{L}$ in the scaled
units. Sign flips give the same TV at every truth. This matches the lower
bound and establishes \eqref{eq:pairprice}. The sign of $L$ gives the
classification.\hfill$\square$

\section{A reversal between five and six positions}\label{sec:parity}
Write $\EE_n,\OO_n$ for the uniform laws on the even and odd subsets of $[n]$,
respectively, and set
\[
 \mu_s=(1-s)\EE_n+s\OO_n,\qquad D_n^{\rm par}(s)=D_n(\mu_s).
\]
Every pattern on $n-1$ positions has one completion of each parity. All proper
marginals are uniform, including at the endpoints. Conversely, with uniform
one-position deletions the probabilities at the ends of every cube edge sum to
$2^{1-n}$. Along two edges the mass is unchanged. This recovers precisely
the displayed family, in agreement with Proposition~\ref{prop:fiber}.
Bogdanov, Ishai, Viola and Williamson use the even and odd laws as an example of
distributions that agree on every $n-1$ coordinates, in work motivated by secret sharing
\cite[Section~1]{Indistinguishability}.

\begin{theorem}[Parity comparison]\label{thm:parity}
For the same reading accuracies and the same uniform proper marginals at a given
length, the odd-minus-even costs are
\begin{equation}\label{eq:gaps}
\begin{array}{c|r}
 n&D_n^{\rm par}(1)-D_n^{\rm par}(0)\\\hline
4&6514659/300647710720\\
5&5399251916875485/5551717568180664664064\\
6&-160127327195187/7358881791123390464
\end{array}
\end{equation}
The four-position curve is strictly increasing. The five-position curve is strictly
concave, has its unique maximum in $(0.658782014,0.658782015)$ and exceeds both
endpoints at $s=1/2$. The six-position curve is strictly decreasing and strictly concave.
\end{theorem}
The parity mixtures are exchangeable, so \cite[Theorem 12]{Partial} also gives the
prices at four and five positions. It does not cover six.

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{figures/parity.pdf}
\caption{Cost relative to even masks, in millionths of total variation. Each panel
has its own vertical scale. At the midpoint the inspection bits are independent
with rate $1/2$.}
\label{fig:parity}
\end{figure}

\subsection{The affine tables}
For $j=n-f$ and $\tau_f=(-1)^f(1-2s)$ put
$c_w=w(1-w)/2$, $a_w=(1+w)/(1-w)$ and $b_w=(2-w)/w$.
The weighted masses of \eqref{eq:weight} are
\begin{equation}\label{eq:affine}
 X_{fe}(w)=\binom nf\binom je c_w^n
 \left(a_w^{j-e} b_w^e+\tau_f\right),\qquad
 X=X(p),\quad Y=X(q).
\end{equation}
Indeed $\mu_s(I)=2^{-n}(1+(1-2s)(-1)^{|I|})$.
In the order correct, wrong, flag, the uninspected and inspected weighted vectors
are $(w,1-w,0)$ and $(w^2,(1-w)^2,w(1-w))$. Their sum and difference are
$2c_w(a_w,b_w,1)$ and $2c_w(1,1,-1)$. Expand the two products.
The table is affine, but the ratios used to keep a reward sharp need not be.
Write $H=Y_{01}-X_{01}$ for the full one-error shortage.

\subsection{Four positions}
The increasing curve in Theorem~\ref{thm:parity} has the formula
\begin{equation}\label{eq:parity4}
 D_4^{\rm par}(s)=\frac{7855450073+3368482791s}{2^{33}(7+3s)},\qquad
 (D_4^{\rm par})'(s)=\frac{6514659}{2^{32}(7+3s)^2}.
\end{equation}
Put $\gamma=1/\psi_3=3(s+3)/(4(3s+7))\in[3/10,9/28]$.
Pay one on a perfect full report and $\gamma$ for a single full error.
With $f=1,2,3,4$ flags pay respectively $1,1/2,1/4,(1+4\gamma)/16$ on
perfection. All omitted payments are zero.

To check the source decision, normalize its score by the posterior probability
of whole-word success under fair completion. The full extension of an input
with $f$ flags then scores $1+\gamma\psi_f$. Every extension retaining one,
two or three flags scores 2. For $f=4$ the full extension ties the original
all-flag report and beats 2. For $f=3$ it ties 2, and for $f=1,2$ it loses to 2
since the native one-error odds per sign are at most $1/3$.
Among reports with one through three signs, adding an available copied sign
multiplies the payment by two and retains at least $p$ of the success probability.
Even one available sign earns at least $p/4>1/7$, the maximum all-flag payment.
On a full input the best partial action drops one sign. Its normalized score is
$1+X_{01}/(4P_0)$ by symmetry, at most $1+\gamma X_{01}/P_0$.
This proves optimality against all actions by Lemma~\ref{lem:copy}.

The entries below are in units of $2^{-35}$ and interpolate linearly by
\eqref{eq:affine}.
\begin{center}
\begin{tabular}{@{}lrr@{\hspace{2em}}lrr@{}}
\toprule
 &Even&Odd&&Even&Odd\\\midrule
$S_4$&2994975&0&$S_0$&$-3726075425$&$-3729070400$\\
$S_3$&23601348&35581248&$H$&33141252&45121152\\
$S_2$&140787450&122817600&$P_3$&63700992&84934656\\
$S_1$&$-543861948$&$-531882048$&$X_{31}$&7077888&28311552\\
\bottomrule
\end{tabular}
\end{center}
Set $t=\gamma(H-4S_4)$. The table gives $S_4\ge0$, $0<t\le(9/28)H<S_3$
and $S_2>0$. Make the transfers
\[
 4\longrightarrow0\ (S_4),\qquad 3\longrightarrow0\ (t),\qquad
 3\longrightarrow1\ (S_3-t),\qquad 2\longrightarrow1\ (S_2).
\]
Each ties copying. Perfect cells match at $f=2,3,4$ and full one-error mass
increases by $4S_4+\psi_3 t=H$.

At $f=2,3$ a cell with errors has target-to-source ratio at most
$(13/12)^{7-f}(3/4)^{f+1}$, below the fraction retained,
$Q_f/P_f\ge(13/12)^4(3/4)^f$. This follows from at least $f+1$ failure
factors among at most eight factors in each erroneous contribution, and at
least four success factors with $f$ failures in each perfect contribution.
Native one-flag errors and full reports with at least two errors have ratio
at most $(13/12)^6(3/4)^2<1$. The two shortages, both positive by the table,
are $-S_0-S_4-t$ and $2(-S_1-S_3-S_2+t)$. These are ordinary masses.
Their sum gives \eqref{eq:parity4} by Lemma~\ref{lem:match}.

\subsection{Five positions}
Here the one-flag row sets the price of a full error.
Pay one for full perfection, $\gamma=1/\psi_1$ for a single full error, and
$2^{-f}(1+\gamma\psi_f)$ on perfection with $f\ge1$ flags.
All other payments vanish. In particular one flag and no errors earns one.
Send $S_f$ from every $f\ge2$ to full reports and send
\begin{equation}\label{eq:fivepar}
 t=\frac{H-\sum_{f=2}^5\psi_f S_f}{\psi_1}
\end{equation}
from one flag to full reports. These transfers tie copying because their normalized
scores both equal $1+\gamma\psi_f$. They match full one-error mass. The only
shortages are perfect full and perfect one-flag reports, so
\begin{equation}\label{eq:fivemass}
 D_5^{\rm par}(s)=-S_0-\sum_{f=2}^5 S_f-t+2(t-S_1).
\end{equation}

\subsection{Six positions}
Now full reports earn one with up to one mistake. With one flag, complete it
fairly and apply the same test, giving payments $(1,1/2)$ for zero and one
errors. With two flags pay one on perfection alone. With $f\ge3$ flags pay
$2^{-f}(1+\psi_f)$ on perfection alone. Keep the two-flag inputs, send $S_f$
from every $f\ge3$ to full reports and send $t=P_1(1-Y_{11}/X_{11})$ from
one flag to full. This time the one-flag single-error cell matches and the
full one-error shortage persists. Perfect two-flag reports are also short.
The four deficits give
\begin{align}
 D_6^{\rm par}(s)
 &= -S_0-\sum_{f=3}^6 S_f-t+2(t-S_1)-4S_2 \notag\\
 &\hspace{1.8em}{}+H-\psi_1 t-\sum_{f=3}^6\psi_f S_f .\label{eq:sixmass}
\end{align}

\topic{Completing the checks at five and six}
Appendix~\ref{app:sign} specifies an exact polynomial test for the following
inequalities, including the endpoints. The payments are bounded and decreasing
in errors. All the comparisons \eqref{eq:copy} hold, with equality for the transfers.
The indicated amounts lie between zero and their respective $P_f$.
At $f\ge1$ subtract the outgoing amount $t_f$ from $P_f$.
For $e\ge1$ the retained mass $(1-t_f/P_f)X_{fe}$ is at least $Y_{fe}$,
with equality at the paid one-flag single error at six. Native full errors
of order at least two already cover their targets. All the stated shortages
are nonnegative, and all other surpluses earn zero. An absent all-flag row
requires no division. Thus Lemma~\ref{lem:match} applies throughout the interval.
Substituting the endpoints yields the last two lines of \eqref{eq:gaps}.
For reproducibility the absolute costs are
\begin{center}
\smalltab
\begin{tabular}{@{}crr@{}}
\toprule
$n$ & Even & Odd\\\midrule
4 & $7855450073/60129542144$ & $175373951/1342177280$\\
5 & $761316759891643/5188870249381888$ & $43150898846705657/294099569220780032$\\
6 & $27731883637036505/171136785840078848$ & $980518806797183/6051711999279104$\\
\bottomrule
\end{tabular}
\end{center}
The same test applied to the second derivatives gives strict concavity at
five and six. At five the derivative has opposite signs at the stated bracket
and $D_5^{\rm par}(1/2)>D_5^{\rm par}(1)$. At six even the derivative at
zero is negative. This finishes the proof of Theorem~\ref{thm:parity}.

\subsection{Why the ordering reverses}
Let $\delta Z=Z(1)-Z(0)$ denote odd minus even and $\Delta_n=q^n-p^n$.
Define
\[
 H_n^0=nq^{n-1}(1-q)-np^{n-1}(1-p),\qquad
 F_f=Q_f\frac{X_{f1}}{P_f}-Y_{f1}\quad(1\le f<n).
\]
Suppose a full report can earn credit for one mistake. On an $f$-flag input,
fair completion contributes $fP_f+X_{f1}$ to the source one-error mass.
Moving the one-error payment to perfection while preserving this source score
changes the target score by $F_f$ per unit of credit.

Put $j=n-f$, $a_p=7$ and $a_q=29/3$. Equation~\eqref{eq:affine} gives
\[
 \frac{X_{f1}}{P_f}
 = j\left(1-\frac{16}{21}\frac{7^j}{7^j+\tau_f}\right).
\]
The only varying part of $F_f$ is
$-\binom nf c_q^n j\frac{16}{21}\frac{7^j((29/3)^j-7^j)}{7^j+\tau_f}$.
Consequently
\begin{equation}\label{eq:correction}
 \delta F_f=(-1)^{f+1}B_f,\qquad
 B_f=2\binom nf c_q^n j\,\frac{16}{21}
       \frac{7^j((29/3)^j-7^j)}{7^{2j}-1}>0 .
\end{equation}
At five the reward gives $D_5^{\rm par}=\Delta_5+N/\psi_1$ where
$N=H_5^0+\sum_{f=1}^4F_f$. Its increase is equivalent to
$\sum_{f=1}^4(-1)^{f+1}B_f>(N(0)/\psi_1(0))\,\delta\psi_1$.
At six a separate two-flag term reverses the direction.

\begin{proposition}[A sufficient test for a parity effect]\label{prop:sensitivity}
For any $n\ge4$ use the form of the six-position reward and transfers above,
replacing six by $n$ in their tables and index ranges. At even parity require
a bounded reward satisfying \eqref{eq:copy}. At odd parity require feasible
transfers, with the reward paying one on every shortage and zero on every
surplus. Then
\begin{equation}\label{eq:dominance}
 2\binom n2(n-3)(c_p^n-c_q^n)>
 \sum_{\substack{3\le f<n\\ f\ {\rm odd}}}B_f
 \quad\Longrightarrow\quad D_n^{\rm par}(1)<D_n^{\rm par}(0).
\end{equation}
\end{proposition}
\begin{proof}
At either endpoint, subtracting the score of copying from the truthful target
score gives
\[
 \Delta_n+H_n^0+A+\sum_{f=3}^{n-1}F_f,\qquad
 A=Q_2-Y_{21}-P_2+X_{21}.
\]
Here $A$ is the change at two flags from fair completion payments
$(3/4,1/4)$ to $(1,0)$. The all-flag row has no native errors.
At even parity the expression is a lower bound by the decision criterion.
At odd parity it equals the simulator's TV, hence is an upper bound,
because the transfers preserve the score of copying and the payments saturate
the signed residuals. Substitution gives $-\delta A=2\binom n2(n-3)(c_p^n-c_q^n)$.
Bounding the positive corrections by \eqref{eq:correction} proves the result.
\end{proof}
At six the loss on the left of \eqref{eq:dominance} exceeds $43/10^6$ and
the positive corrections total less than $30/10^6$. The test needs only the
specified bound on each side and makes no assumption about larger lengths.

\FloatBarrier
\section{Sharp bounds from four prescribed triples}\label{sec:range}
At four positions the sign in \eqref{eq:fiber} is $(-1)^{|J|}$, in the notation
of Proposition~\ref{prop:fiber}. The increasing curve for uniform triples in
\eqref{eq:parity4} might suggest checking only the two endpoints for other data.
Even with equal inspection rates this can give a degenerate estimate for a
nondegenerate range.

\begin{theorem}[Two equal minima]\label{thm:range}
Put $\alpha=51072/1496543$. Give each triple pattern of weight zero or one
probability $(2-\alpha)/8$ and each other pattern probability $\alpha/8$.
Let $U$ inspect one uniformly chosen site. Every completion is of the form
\begin{equation}\label{eq:singleton}
 \nu_s=(1-\alpha)U+\alpha((1-s)\EE_4+s\OO_4),\qquad 0\le s\le1.
\end{equation}
Set $m_0=384238550497/3138478145536$ and $C=717937857/12553912582144$.
Then
\begin{equation}\label{eq:gain4}
 D_4(\nu_s)=m_0+C\,\frac{s(1-s)}{(s+3)(47-3s)}.
\end{equation}
The sharp range is $[m_0,m_0+C/(320+8\sqrt{1551})]$.
Both endpoints of the parameter interval minimize the price.
The unique maximum is at $s_*=\sqrt{141}/(\sqrt{141}+\sqrt{176})$.
\end{theorem}
The laws $\nu_s$ are exchangeable, so the prices \eqref{eq:gain4} are also instances of
\cite[Theorem 12]{Partial}.

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{figures/marginals.pdf}
\caption{The remaining freedom after all one-position deletions are prescribed.
Left, the excess in Example~\ref{ex:pairs} vanishes at $t=557/5697$.
Right, the increase above the common endpoint price in Theorem~\ref{thm:range}.
The left panel uses millionths of total variation and the right uses billionths.}
\label{fig:marginals}
\end{figure}

\begin{proof}
Each triple sees the four possible singleton projections with equal probability
under $U$, and the two parity laws have uniform triples. Thus every law in
\eqref{eq:singleton} gives the required data. All rates are $(1+\alpha)/4$.
The full inclusion $d=\alpha(1-s)/8$ cannot be negative. It cannot exceed
$\alpha/8$ because the size-three masks have mass zero at $s=0$.
Proposition~\ref{prop:fiber} now proves exhaustion even among nonsymmetric laws.

The weighted tables for $\nu_s$ mix \eqref{eq:affine} with the singleton
contribution, the coefficient of $z^fy^e$ in
\[
 (w^2+(1-w)^2 y+w(1-w)z)(w+(1-w)y)^3 .
\]
Pay $(1,\gamma)$ for zero and one error on full
reports, with $\gamma=1/\psi_2$. For $f\ge1$ pay
$2^{-f}\max(2,1+\gamma\psi_f)$ on perfection only. Other payments vanish.
Send $S_4,S_3$ to full reports and send
\[
 t=\gamma\big(H-4S_4-\psi_3 S_3\big)
\]
from two flags to full and $S_2-t$ from two flags to one.
As before, each transfer ties copying, and full one-error mass matches.
The test of Appendix~\ref{app:sign} verifies \eqref{eq:copy}, the capacities
and coverage of errors throughout $[0,1]$. Only the full and one-flag perfect
cells remain short. Lemma~\ref{lem:match} gives
\[
 D_4(\nu_s)=-S_0-S_4-S_3-t+2(-S_1-S_2+t).
\]
Substitution gives \eqref{eq:gain4}. The value of $\alpha$ equates the endpoint
prices. For a rational witness to strictness,
$D_4(\nu_{1/2})=1536955329049/12553912582144>m_0$.
For $0<s<1$ the reciprocal of the varying fraction is
$141/s+176/(1-s)+3$. Its minimum is
$(\sqrt{141}+\sqrt{176})^2+3=320+8\sqrt{1551}$ at $s_*$.
\end{proof}

\subsection{Other triple data}
For each truth the derivative of a labelled record probability with $f$ flags
in the direction of increasing $d$ in \eqref{eq:fiber} is
$(-1)^{4-f}2^f[w(1-w)]^4$. Indeed it is the product of the four
inspected-minus-uninspected differences in \eqref{eq:channel}.
There are $\binom4f2^{4-f}$ such records. Comparing the same kernel at two
parameter values, using TV contraction and interchanging the values, gives
\begin{equation}\label{eq:mesh}
 |D_4(\mu_d)-D_4(\mu_{d'})|
 \le128\big([p(1-p)]^4+[q(1-q)]^4\big)|d-d'| .
\end{equation}
A finite mesh therefore bounds both extrema to within this constant times its
covering radius, plus any certified error at the mesh points.

For rational data there is also a finite exact procedure. Express TV using
upper bounds for each positive residual and minimize the maximum of their row
sums. The constraints on the kernel are row sums and nonnegativity.
Each linear programming basis has entries rational in $d$ wherever its
determinant is nonzero. Partition the interval at determinant roots,
feasibility boundaries and value crossings, discarding identically zero
polynomials. On each open piece the optimal value is a rational function.
Its stationary points and the piece endpoints suffice, using continuity
from \eqref{eq:mesh} at singularities. This describes an exact method without
an efficiency claim.

\FloatBarrier
\section{The onset of independent disclosure}\label{sec:onset}
Now inspect the positions independently with a common probability $r$.
Write $\DD_n(r)$ for the cost. When $r=0$, the likelihood ratio for a record
with $e$ errors at a fixed truth is
\begin{equation}\label{eq:lambda}
 \Lambda_n(e)=(13/12)^{n-e}(3/4)^e,\qquad
 k_n=\max\{e:\Lambda_n(e)>1\}
     =\left\lfloor n\frac{\log(13/12)}{\log(13/9)}\right\rfloor .
\end{equation}
There are no likelihood ties. For $e<n$ the factor 13 cannot cancel, and
at $e=n$ the ratio is less than one. Put $k=k_n$.
Copying and the decision accepting up to $k$ mistakes give the baseline
\begin{equation}\label{eq:base}
 D_0=\DD_n(0)=
 \Prb\{\Bin(n,1-q)\le k\}-\Prb\{\Bin(n,1-p)\le k\}.
\end{equation}
Here $D_0$ always means zero disclosure at the stated length.

\subsection{The optimal face at zero}
At baseline the identity simulator is optimal. A bounded record reward with
a matching gap must saturate the strict TV signs on every full record at
each truth. Its full payments must therefore be $\ind_{e\le k}$.
For a decreasing count reward the remaining payments at $f\ge1$ can be
chosen subject to the source inequalities
\[
 \Ex R\big(f,\Bin(n-f,1-p)\big)\le\Prb\{\Bin(n,1-p)\le k\}.
\]
These are necessary and sufficient by Lemma~\ref{lem:copy}, since the full
records are the only inputs of positive probability. This part of the optimal
face suffices to identify the first excess.

At rate $r$ put $c_w'=w(1-w)$, $A_w=w-c_w'r$ and $B_w=1-w-c_w'r$.
Write $u=B_p/A_p$, $v=B_q/A_q$ and $h=1/(1+u)$. The signs at the source
have independent posterior correctness $h$ and $0<v<u$. The ordinary cell
mass and its first possible coefficient are
\begin{align}
 Z_w(f,e)&=\binom nf(2c_w'r)^f\binom{n-f}{e}
                    A_w^{n-f-e}B_w^e,\label{eq:ordinary}\\
 L_w(f,e)&=\binom nf(2c_w')^f\binom{n-f}{e}
                    w^{n-f-e}(1-w)^e.\label{eq:leading}
\end{align}
Thus $Z_w(f,e)=r^f L_w(f,e)+O(r^{f+1})$ at fixed $n$, and
\begin{equation}\label{eq:shift}
 \frac{L_q(f,e)}{L_p(f,e)}=\Lambda_{n+f}(e+f).
\end{equation}
For fixed $f$ and $r>0$, $Z_q/Z_p$ decreases strictly with $e$ since each
additional error multiplies this ratio by $v/u$.

Fair completion followed by the hidden test pays
\begin{equation}\label{eq:hamming}
 W_f(e)=2^{-f}\!\!\sum_{\substack{0\le i\le f\\i+e\le k}}\binom fi .
\end{equation}
Copying is optimal for this reward at every rate. Deleting a native sign only
substitutes a fair guess for a better one. Moreover, completing all flags
recovers the hidden experiment, so the reward gap remains $D_0$.
On one-flag reports $W_1(k)=1/2$. With the remaining payments fixed,
this can be raised to $p$ at baseline, since the last bit of a full source
record is correct with probability $p$. At rate $r$ the analogous cap from
a full input is $h$. At this cap, erasing one sign ties reporting all signs.

\begin{theorem}[Next-length criterion]\label{thm:onset}
At the specified accuracies and for each fixed $n\ge1$, as $r\downarrow0$,
\[
 \DD_n(r)-D_0=
 \begin{cases}
 (p-\tfrac12)\big(L_q(1,k)-L_p(1,k)\big)r+O(r^2),
       & k_{n+1}=k+1,\\
 L_q(2,k-1)r^2/13+O(r^3),& k_{n+1}=k\ge1,\\
 0\ \text{on an initial interval},& k_{n+1}=k=0 .
 \end{cases}
\]
The first two coefficients are positive in their respective cases.
Whenever $k\ge1$, $\DD_n(r)>D_0$ at every $0<r\le1$.
\end{theorem}

\begin{proof}
\emph{The next radius grows.}
By \eqref{eq:shift} this is exactly the case $L_q(1,k)>L_p(1,k)$.
Raise $W_1(k)$ to $h$. A full input ties erasing one sign, and a one-flag
input still prefers copying since guessing its flag would pay $1/2$ at the
boundary. Other output flag counts have unchanged payments.
Inputs with at least two flags have total source mass $O(r^2)$ and can
raise the best source score above copying by at most that amount.
The truthful target-minus-source gain is
$(h-1/2)(Z_q(1,k)-Z_p(1,k))$, proving the first-order lower bound.

For the upper bound, erase a uniformly chosen sign on the fraction
\[
 \frac{Z_q(1,k)-Z_p(1,k)}
 {\Prb_p(f=0)\,\Prb\{\Bin(n-1,1-h)=k\}}
\]
of full inputs and otherwise copy. The numerator is positive of order $r$
and the denominator has a positive limit. The erased records have the
native one-flag error law. At one flag the $e=k$ mass now matches, the
shortages lie at $e<k$, and the surpluses at $e>k$, by the decreasing
likelihood ratio within that row. The full signs of the residuals persist by
continuity from zero. All these cells saturate the reward inequality and the
remaining cells have total mass $O(r^2)$. Erasure ties copying, so the
simulated TV has the same linear coefficient.

\smallskip
\emph{The next radius stays fixed at zero.}
For every $f>0$,
\[
 L_q(f,0)/L_p(f,0)=(13/12)^n(3/4)^f<1.
\]
The inequality at $f=1$ uses $k_{n+1}=0$.
At small positive rates retain the fraction $Z_q(f,0)/Z_p(f,0)$ of each
flagged row and complete the rest fairly. Perfect flagged masses match,
errors are covered and the strict full signs persist. All completions tie copying
under $W$, which is therefore sharp.

\smallskip
\emph{Two flags when the radius is positive.}
Since $(13/12)^3(3/4)<1$ we have $k<n/4$. Put
\[
 \rho=\frac{n-1-k}{k}u,\qquad \eta=\tfrac14\min(1,\rho).
\]
Replace the two entries $(W_2(k-1),W_2(k))=(3/4,1/4)$ by
\begin{equation}\label{eq:twoshift}
 \big(3/4+\eta,\ 1/4-\eta/\rho\big).
\end{equation}
This modification stays within the payment bounds. For any two-flag action
the ratio of the source probabilities of $k$ and $k-1$ errors is at least
$\rho$. Indeed each reported sign has posterior error odds at least $u$,
including reversed signs and fair guesses. For a deterministic action,
conditional on its input, sum over all $(k-1)$-subsets of errors and add one
more error. There are $n-1-k$ available signs and each $k$-subset is counted
$k$ times. Every native sign has odds exactly $u$, so equality holds on
copied two-flag records. The correction leaves the best source score fixed.

At the target the corresponding ratio on native two-flag reports is $\rho v/u$.
The gain is
\begin{equation}\label{eq:gain2}
 \eta(1-v/u)Z_q(2,k-1)>0\qquad (0<r\le1).
\end{equation}
This argument works regardless of the next radius. At zero, $\rho(0)\ge1$
because $n\ge4k+1$, while $v(0)/u(0)=9/13$. The quadratic coefficient
of \eqref{eq:gain2} is therefore $L_q(2,k-1)/13$.

When $k_{n+1}=k\ge1$, retain the fraction $Z_q(f,k)/Z_p(f,k)$ at $f=1,2$
and complete the rest. Copy the other inputs. The limiting fractions are
$\Lambda_{n+1}(k+1)<1$ and $(3/4)\Lambda_{n+1}(k+1)$, respectively.
In each of these two rows, $e=k$ matches and the deficits lie below $k$.
Only the two-flag deficit at $k-1$ might earn less than one. Its payment
differs from one by $O(r)$ on $O(r^2)$ mass, also when $\rho(0)=1$.
All moves tie copying. Full residuals retain their strict signs, and the
remaining flagged rows cost $O(r^3)$. This matches the quadratic lower bound.
\end{proof}

\begin{corollary}[First failure with a nonzero term]\label{cor:nine}
At lengths one through three the price is initially flat. At four it starts
linearly and at five through eight it starts quadratically. Nine is the first
length with a nonzero excess whose leading power differs from $k_n+1$.
In fact $k_9=1$, $k_{10}=2$ and
\[
 \DD_9(r)-\frac{1498763429}{8589934592}
   =\frac{4156824177}{274877906944}r+O(r^2).
\]
\end{corollary}
\begin{proof}
Compare $13^{n-e}3^e$ with $12^{n-e}4^e$ in \eqref{eq:lambda} for
$n=1,\ldots,10$ and substitute in Theorem~\ref{thm:onset}.
\end{proof}

\section{How five positions leave the initial regime}\label{sec:five}
At five the baseline accepts one mistake. To recover the five regimes of
\cite[Section 9]{Partial}, put $(A,B)=(A_p,B_p)$ and $(a,b)=(A_q,B_q)$.
In the notation of \eqref{eq:weight},
\[
 P_f=\binom5f A^{5-f}(c_p'r)^f,\quad
 Q_f=\binom5f a^{5-f}(c_q'r)^f .
\]
Here $\psi_f=\ell_f=f+(5-f)u$. The source cells have mass
$2^fP_f\binom{5-f}e u^e$, the target cells $2^fQ_f\binom{5-f}e v^e$.
In particular,
\[
 u-v=\frac{8(32-21r)}{39(4-r)(16-3r)}>0,\qquad 1/9\le u\le1/3.
\]

\subsection{An improved Hamming reward}
Keep \eqref{eq:hamming} on full and one-flag reports. At $f\ge2$ pay
$2^{-f}(1+\ell_f)$ for perfection alone. Denote this reward by $R_*$.
It is bounded because $u\le1/3$. The same change with one flag would pay
$1+2u>1$. For any action with $f\ge2$, the ratio of one error to perfection
is at least $(5-f)u$ at the source, with equality when copying native signs.
Thus transferring the one-error credit to perfection cannot improve the
conditional source score and leaves the copying score unchanged.
At the target the ratio is $(5-f)v$. The resulting lower bound is
\begin{align}
 D_*(r)&=D_0+(u-v)\sum_{f=2}^4(5-f)Q_f \notag\\
 &=\frac{34039}{262144}
   +\frac{1285245r^2(32-21r)(9r^2-128r+512)}
          {137438953472(4-r)} .\label{eq:fivefirst}
\end{align}
It is strictly above the baseline at every positive rate.
Two flags give the leading coefficient $1285245/33554432$.
The terms with three and four flags are needed for equality even at arbitrarily
small positive rates.

\subsection{Filling the full one-error cell}
Set
\[
 L=\Delta_5+S_0,\qquad H=5(vQ_0-uP_0),\qquad V=P_1-(v/u)Q_1 .
\]
Release of $f$ flags contributes $\ell_f$ units of full one-error mass per
unit of weighted perfect mass. Since $\ell_f$ increases with $f$, start with
as many flags as possible. First send $b_2=\pos{-S_2}$ from three to two
flags. The remaining capacities are
\begin{equation}\label{eq:capacities}
 (C_5,C_4,C_3,C_2,C_1)=(S_5,S_4,S_3-b_2,\pos{S_2},V).
\end{equation}
For $f=5,4,3,2,1$, in that order, send to full reports
\begin{equation}\label{eq:alloc}
 t_f=\min\left(C_f,\frac{H-\sum_{g>f}\ell_g t_g}{\ell_f}\right).
\end{equation}
Send each unused $C_f-t_f$ for $f>1$ to one flag. Use disjoint fractions
of the original inputs and copy everything else. At zero rate copy all rows.

\begin{theorem}[The five-position curve]\label{thm:five}
The rule \eqref{eq:alloc} is optimal on $[0,1]$.
With $T=\sum_ft_f$ its cost is
\begin{equation}\label{eq:fullfive}
 \DD_5(r)=2(L+T)+(Q_0-P_0-T)+
          \left(H-\sum_{f=1}^5\ell_f t_f\right).
\end{equation}
It equals $D_*(r)$ up to the first switch in $(0.144326759,0.144326760)$.
At $r=1$ the cost is $209748781571/1271310319616$.
\end{theorem}

\begin{figure}[htb]
\centering
\includegraphics[width=\linewidth]{figures/five.pdf}
\caption{Excess over the hidden price at length five. The initial curve and its
quadratic term agree to second order. On the full interval the optimal value
separates from the lower bound in \eqref{eq:fivefirst} after the first switch.
Vertical marks locate the four changes of reward.}
\label{fig:five}
\end{figure}

\begin{proof}
The polynomial signs below give nonnegative capacities, $L\ge0$,
$H>0$ and $\sum C_f<-S_0$. At $f\ge2$ perfect mass matches.
A newly guessed sign has error odds one and a native sign has odds $u>v$.
Thus, for each fixed pattern of $e$ errors, the odds relative to perfection
after a transfer are at least $u^e$. This also covers the transfer from
three flags to two. At one flag the rule keeps at least $(v/u)Q_1$,
enough to cover every error. At zero flags $A^3B^2\ge a^3b^2$ already
covers two errors and $u>v$ covers higher errors.
Conservation of total weighted perfect mass gives the one-flag perfect
deficit $2(L+T)$. Full perfection and one full error give the other two
terms of \eqref{eq:fullfive}. All three are nonnegative.

Initially $S_2\ge0$ and $H\ge\sum\ell_f C_f$. The rule retains $Q_f$
at $f\ge2$ and $(v/u)Q_1$ at one flag, sending the remainder to full
reports. Fair completion ties copying under $R_*$. All surpluses earn
zero, the one-flag single-error mass matches, and all shortfalls earn one.
This proves equality in \eqref{eq:fivefirst} there.

Once the full one-error demand is met, let $i$ be the last flag count
sending positive mass to full reports and take $\theta=1/\ell_i$.
Then $1\le i\le4$ as verified below. Pay $(1,\theta)$ on the first
two full cells, and at $f>0$ pay only on perfection at
\[
 2^{-f}M_f,\qquad M_f=\max(2,1+\theta\ell_f).
\]
Here $1/5\le\theta\le1/(1+4u)$, so $M_1=2$, $M_2\le3$ and
$M_f\le6$ for $f\ge3$. The payments are bounded.
Normalize by the best posterior whole-word success probability under
fair completion. For a flagged input at $f$, a partial extension to $g\le f$
flags scores $M_g\le M_f$ and the full extension scores $1+\theta\ell_f$.
Dropping one sign multiplies normalized success by $(1+u)/2$.
Since $\ell_{f+1}-\ell_f=1-u$ and $\theta\le1$,
$M_f\ge(1+u)M_{f+1}/2$. On a full input the best partial score is
$1+u\le1+5\theta u$. These inequalities and Lemma~\ref{lem:copy}
prove optimality of copying.

Transfers to full reports use $f\ge i$ and those to one flag use
$f\le i$. If three flags send to two, then $i\ge3$. All transfers
therefore tie copying. The only possible shortages are perfect records
at zero and one flag. This matches \eqref{eq:fullfive}.
In this regime the reward gap simplifies to
\[
 W^{(i)}=\Delta_5+L+\theta H-
             \sum_{f=1}^5 S_f\pos{\theta\ell_f-1}.
\]

\topic{Switches and sign checks}
For $f=2,\ldots,5$ let
\[
 G_f=H-\sum_{g=f}^5\ell_g S_g,\qquad
 G_1=G_2-\ell_1 V,\qquad G_{3\to2}=G_3-\ell_3 S_2 .
\]
The last expression accounts for the preliminary transfer when $S_2<0$.
The following signs run from constant to highest power after putting
$x=r/(1-r)$ and clearing positive denominators. Substitute
\[
 (A,B,c_p'r,a,b,c_q'r)=
 \frac{(192+144x,\,64+16x,\,48x,\,208+169x,\,48+9x,\,39x)}
 {256(1+x)} .
\]
For a row with a root, $k$ means the root in the \emph{rate} $r$ lies
strictly between $k/10^9$ and $(k+1)/10^9$.
\begin{center}
\smalltab
\begin{tabular}{@{}llr@{\hspace{1.3em}}llr@{}}
\toprule
Quantity&Signs&$k$&Quantity&Signs&$k$\\\midrule
$S_5$&\texttt{00000+}&&$H$&\texttt{++++++}&\\
$S_4$&\texttt{0000++}&&$AG_5$&\texttt{+++++++}&\\
$S_3$&\texttt{000+++}&&$AG_4$&\texttt{++++++-}&913066777\\
$S_2$&\texttt{00+++-}&775457485&$AG_3$&\texttt{+++++--}&733039898\\
$S_3+S_2$&\texttt{00++++}&&$AG_2$&\texttt{+++++--}&706907107\\
$L$&\texttt{0+++++}&&$ABG_1$&\texttt{+-------}&144326759\\
$BV$&\texttt{0++++++}&&$AG_{3\to2}$&\texttt{++++---}&692146726\\
$A^3B^2-a^3b^2$&\texttt{++++++}&&$B(-S_0-\sum C_f)$&\texttt{+++++++}&\\
\bottomrule
\end{tabular}
\end{center}
Here $\sum C_f=S_5+S_4+S_3+S_2+V$. Endpoints use the first and last
coefficients. Every changing row has one sign change. Dividing by the
power of its first negative term gives a strictly decreasing expression
on $x>0$ with a unique zero. Direct rational substitution gives opposite
strict signs at the displayed bracket endpoints.

Let $\rho_f$ be the root of $G_f$ for $f=1,\ldots,4$. The successive
optimal decisions are
\[
\begin{array}{c|ccccc}
r &[0,\rho_1]&[\rho_1,\rho_2]&[\rho_2,\rho_3]&[\rho_3,\rho_4]&[\rho_4,1]\\\hline
\text{reward}&R_*& i=1&i=2&i=3&i=4 .
\end{array}
\]
Indeed $G_5>0$ and, while $S_2\ge0$, the $G_f$ give the residuals
after all capacities down to $f$ have been used. If $S_2<0$ then
$S_3+S_2>0$ and $G_{3\to2}<0$, so even the reduced capacity at three
suffices to finish by that step. Only the switch governed by $G_4$
remains. At a switch either adjacent reward works by continuity.
By direct subtraction $D_*-W^{(1)}=(1-1/\ell_1)G_1$ at every rate, with $W^{(1)}$
understood as the corresponding reward gap. Its source inequalities hold
independently of the transfers. Thus $G_1<0$ proves strict separation
from $D_*$ after $\rho_1$.
Substituting $r=1$ gives the stated final value.
\end{proof}

\section{Exact initial intervals from six to nine}\label{sec:initial}
The two mechanisms in Theorem~\ref{thm:onset} can be seen on whole intervals.
For $n=6,7,8$ the simulator fills in flags. At $n=9$ it sometimes erases
a sign. We give the exact rules, including what happens to the two-flag row
when one flag is the preferred destination.

\begin{proposition}\label{prop:initial}
In each row of Table~\ref{tab:initial} the rules below match on
$[0,r_{\max}]$ and
$\DD_n(r)=D_0+C r^a+O(r^{a+1})$ at zero.
The stated intervals need not be maximal.
\end{proposition}

\begin{table}[htb]
\centering
\caption{Leading excess at fixed length and the interval certified by the given rule.}
\label{tab:initial}
\smalltab
\begin{tabular}{@{}crcrr@{}}
\toprule
$n$ & $D_0$ & $a$ & $C$ & $r_{\max}$\\\midrule
6 & $2552131/16777216$ &2& $50124555/1073741824$ & $1/10$\\
7 & $22336073/134217728$ &2& $912266901/17179869184$ & $1/10$\\
8 & $745095577/4294967296$ &2& $3953156571/68719476736$ & $1/100$\\
9 & $1498763429/8589934592$ &1& $4156824177/274877906944$ & $1/100$\\
\bottomrule
\end{tabular}
\end{table}

\begin{proof}
Use $X_{fe}=2^{-f}Z_p(f,e)$ and $Y_{fe}=2^{-f}Z_q(f,e)$ as in
\eqref{eq:weight} and \eqref{eq:ordinary}. We list payments as pairs
$(R(f,0),R(f,1))$, taking all higher entries to be zero. On full reports
pay $(1,1)$ throughout. As usual skip absent rows and copy unused inputs.

\topic{Six to eight}
Use the payments
\[
 \begin{array}{c|ccc}
 f&1&2&3\le f\le n\\\hline
 (R(f,0),R(f,1))&
 (1,1/2)&
 \big(1,\tfrac14(1-\tfrac1{(n-2)u})\big)&
 \big(2^{-f}(1+f+(n-f)u),0\big).
 \end{array}
\]
The two-flag payment for perfection reaches one before all the credit for
a single error is spent. Retain weighted perfect mass $Q_f v/u$ at $f=1,2$
and $Q_f$ at $f\ge3$. Send the rest to full reports. This matches single
errors at $f=1,2$ and perfection at $f\ge3$. The full rows are short at
zero and one error. These two deficits together with the flagged perfect
deficits at $f=1,2$ give
\begin{equation}\label{eq:sixthrough}
 \DD_n(r)-D_0=(u-v)\left(\frac{Q_2}{u}+
                         \sum_{f=3}^{n-1}(n-f)Q_f\right).
\end{equation}
One can also obtain this expression from the change in target payments
relative to \eqref{eq:hamming}. Each source transfer ties copying.

\topic{Nine}
Use the payments
\[
 \begin{array}{c|ccc}
 f&1&2&3\le f\le9\\\hline
 (R(f,0),R(f,1))&
 (1,h)&(1,3h/7)&\big(2^{1-f}(1+h(f-1+(9-f)u)),0\big).
 \end{array}
\]
Send $T_2=P_2-Q_2v/u$ and $T_f=S_f$ for $3\le f\le9$ to one flag.
In units of weighted perfect mass define
\[
 t=\frac{Y_{11}-X_{11}-\sum_{f=2}^9(f-1+(9-f)u)T_f}{8u},
 \qquad M=P_0-2ht .
\]
On the fraction $2ht/P_0$ of full inputs erase one sign, chosen uniformly.
Indeed erasing a sign multiplies the weighted perfect mass by
$(1+u)/2=1/(2h)$, since that sign may have been wrong. The erased records
add $t$ to weighted one-flag perfection and $8ut$ to the weighted mass
with one flag and one error. Thus the latter cell matches exactly.
The four ordinary deficits are
\begin{align}
 \DD_9(r)={}&Q_0-M+9(vQ_0-uM)\notag\\
 &+2\left(Q_1-P_1-\sum_{f=2}^9T_f-t\right)+4Q_2(1-v/u).
 \label{eq:nine}
\end{align}
At two flags the matched cell has one error. The perfect cell there is
still short, giving the last term. It affects the exact price even though
it does not affect the linear coefficient.

\topic{Verification}
With $f$ input and $g$ output flags the best action at that size uses
$d=n-\max(f,g)$ native signs and $b=\max(f-g,0)$ guesses. By
Lemma~\ref{lem:copy} its conditional score is
\begin{equation}\label{eq:indscore}
 h^d 2^{-b}\big(R(g,0)+(du+b)R(g,1)\big).
\end{equation}
Using the polynomial test of Appendix~\ref{app:sign} over the respective
intervals, this score never exceeds that for $g=f$ and is equal to it for
every move used above, including erasure. All fractions are admissible.
The retained native masses already cover higher errors in every row,
and all listed deficits are nonnegative. Thus Lemma~\ref{lem:match}
applies. Substitution into \eqref{eq:sixthrough} and \eqref{eq:nine}
gives Table~\ref{tab:initial}. At $n=9$, extending the same rule to $r=1/10$
would leave too few full reports with two errors. In particular, the
zero payment there would no longer certify equality.
\end{proof}

\section{What the calculations distinguish}
The probability of inspecting each site separately does not specify
which disagreements can be seen together. Even all one-site deletions
can leave that question open. At three positions the sign of a single
affine expression decides whether whole-word guessing is optimal. At
four positions the ambiguity can enter twice, through the available
mass and through the price of matching an error. This is why an
interior extremum is possible even on a line segment of laws.

A different question arises when the law itself is fixed by a rate.
At zero disclosure the full-record test is forced. There is still freedom
in what it pays on flagged reports. Comparing the one-flag boundary with
the likelihood ratio at the next length distinguishes a linear onset from
a quadratic one. These fixed-length conclusions leave open, among other
questions, how the sign of the parity effect varies at higher lengths
and which other triple data give an interior extremum.

\appendix
\section{Exact sign checks and reproduction}\label{app:sign}
For clarity we specify the arithmetic behind the interval assertions.
These sign tests use rational arithmetic and require no numerical optimization.

\subsection{Testing a rational inequality}
Use $z=s$ on the mixture intervals and $r=r_{\max}z$ on the independent
intervals of Table~\ref{tab:initial}. Cancel the proposed difference to
$N(z)/D(z)$ with $D(0)>0$. For $P(z)=\sum_{j=0}^{d}p_j z^j$ compute
\[
 b_i(P)=\sum_{j=0}^i p_j\binom{d-j}{i-j},\qquad 0\le i\le d .
\]
These are the coefficients of $(1+x)^dP(x/(1+x))$. Take $b(0)=(0)$.
For a weak inequality require all $b_i(N)\ge0$ and all $b_i(D)>0$.
For a strict inequality additionally require positive first and last
numerator coefficients. This suffices on the closed interval by evaluation
at $x=0$, at positive $x$, and by the limit at infinity. When necessary
apply the same test to $z/2$ and $(1+z)/2$, allowing at most four successive
bisections. An identity requires zero numerator. Brackets for roots use
exact endpoint signs and the separate uniqueness arguments in the text.

\subsection{Quantities tested}
For the five- and six-position parity paths and the four-position path
\eqref{eq:singleton}, let $\pi_m$ be the given probability of inspecting
$m$ sites. Extract $X_{fe}$ and $Y_{fe}$ as the coefficients of $a^f b^e$
at $w=p,q$ in
\[
 \sum_{m=0}^n\pi_m\left(w^2+(1-w)^2b+w(1-w)a\right)^m
                         \left(w+(1-w)b\right)^{n-m}.
\]
Use \eqref{eq:ordinary} divided by $2^f$ on the independent intervals.
The following steps specify the finite lists of inequalities.
\begin{enumerate}
\item For each $f$ check $1\ge R(f,0)\ge R(f,1)\ge0$, using zero for an
absent payment. For every $g\ne f$ subtract the score for $g$ from that for
$f$ using \eqref{eq:copy} or \eqref{eq:indscore}. Check identity on every
transfer and nonnegativity otherwise.
\item On the mixture paths write $a_f,b_f$ for transfers from $f>0$ to
full and one-flag reports, respectively. Require $a_f,b_f\ge0$,
$K_f=P_f-a_f-b_f\ge0$ and $K_f X_{fe}-P_f Y_{fe}\ge0$ for $e\ge1$.
Check equality at $(f,e)=(1,1)$ for six. The comparison after clearing
$P_f$ is needed only on positive rows. The only disappearing row has
$f=n$ and no errors. Check $X_{0e}\ge Y_{0e}$ for $e\ge2$.
Check the perfect matches and the signs of the remaining ordinary deficits
by adding to $K_1$ the incoming $\sum b_f$, and to $P_0,X_{01}$ the
amounts $\sum a_f,\sum\psi_f a_f$. Check the derivatives and endpoint
comparisons on the resulting rational prices.
\item For independent inspections apply the indicated retention fractions
to each cell, cancelling powers of $r$ first. Compare each resulting mass
with its target. Check equality in the designated cells and the indicated
signs on both sides. At six to eight add the incoming perfect and single-error
masses to the full row as above. At nine check $t\ge0$, $M>0$, add the
incoming amounts to the one-flag row and scale native full masses by
$M/P_0$. For higher errors it suffices to keep only native mass. In every
case check the ordinary sum of deficits against
$\sum_{f,e}2^f(Y_{fe}-X_{fe})R(f,e)$. For Table~\ref{tab:initial}
divide the excess by $r^a$, check positivity and evaluate the cancelled
quotient at zero.
\end{enumerate}
The counts include auxiliary identities and comparisons. The interval
column counts successful tests on the final subintervals.
\begin{center}
\smalltab
\begin{tabular}{@{}lrrr@{}}
\toprule
Calculation & Identities & Interval signs & Largest degree\\\midrule
\texttt{curves.py} (three mixture paths) &161&253&12\\
\texttt{initial.py} (initial intervals) &90&568&17\\
\bottomrule
\end{tabular}
\end{center}

\subsection{From formulas to labelled records}
The accompanying \texttt{checks} directory supplies the exact witnesses,
the sign tests and their expected outputs. The three-position laws,
uniform triples at four, and the full five-position curve use
\texttt{rules.py}, \texttt{algebra.py} and \texttt{records.py}.
These files count visible signs $j=n-f$ when indexing rewards and
tables. For example the switch labelled \texttt{ABG4} is $ABG_1$ in
Section~\ref{sec:five}. The other routines use the flag index $f$.
In particular \texttt{rules.four} is the uniform-triple path while
\texttt{witness.mixture} at four gives \eqref{eq:singleton}.

As a separate check, \texttt{records.py} examines all 177 equal-rate
three-position laws with masses in eighths. Among the 153 sets of pair
data, 117 force sharpness, 35 force strictness and one allows both.
The code also tests particular four- and five-position rates.
The program \texttt{labelled.py} uses \texttt{witness.py} to test
15 mixtures and 16 independent laws and reconstructs the interval for
3,876 four-position laws with masses in quarters and two interior
examples. The record checks reject ten and eleven invalid inputs or certificates,
respectively. These tests check the translation between cells and records.
The interval results use the arguments above.

\section*{A note on process}\phantomsection\label{sec:process}
\addcontentsline{toc}{section}{A note on process}
Learned Response Labs is a research collaboration between the author and AI systems.
The proofs, text, software and other artifacts of this program were primarily generated by
AI coding harnesses (OpenAI Codex and Anthropic Claude Code) operating adversarially:
results were reviewed in multi-model audits, each system checking work produced by the other.
The author designed and directed the research program.

The decision to circulate this paper, and the judgment that the process behind it makes the
results worth a referee's time, are the author's. The results are offered as proof candidates
pending external review.

\smallskip
\noindent\copyright\ 2026 Adam Guetz. Text and figures are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0} and original software under
\href{https://www.apache.org/licenses/LICENSE-2.0}{Apache 2.0}.

\phantomsection
\addcontentsline{toc}{section}{References}
\small
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}